\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Complemented character spaces and summing operators on uniformly convergent Taylor series},
pdfauthor={Ziming Wang},
pdfsubject={Complemented finite spectra and absolutely summing operators}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\allowdisplaybreaks[1]
\title{\bfseries Complemented character spaces and summing operators on uniformly convergent Taylor series}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.15em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
On the space $U$ of uniformly convergent Taylor series we construct a compact
operator into $\ell_2$ which is not $p$-summing for any finite $p\ge1$.
This answers the question in \cite[Remark~12]{PI} for $p=2$.
For maps into $\ell_2^m$ the largest ratio of summing norm to operator
norm has order $1+\sqrt{m/p}$. The main step is a complemented embedding
into $U$ of the span of any finite set of characters on a compact abelian
group. The bound is independent of both the group and the spectrum.
We also prove $U\simeq c_0(U)$.
\end{abstract}

\tableofcontents

\section{Introduction}
\subsection{Background and motivation}

Let $A$ be the disc algebra on $\T=\R/\Z$, and write $e(t)=\exp(2\pi i t)$.
For $f\in A$ set $S_n f(t)=\sum_{k=0}^n\widehat f(k)e(kt)$, with $S_n=0$ for $n<0$.
We consider the space
$$
U=\{f\in A\mid S_nf\longrightarrow f\ \text{uniformly}\},
\quad \|f\|_U=\sup_n\|S_nf\|_\infty .
$$
The norm of $U$ controls each section of a Taylor series. Does it also
force a bounded operator from $U$ into Hilbert space to be $2$-summing?
The distinction between $U$ and its dual is important here. In his
Warsaw address Bourgain \cite[p.~948]{Bo} asked whether every bounded
operator from $U^*$ into $\ell_2$ is absolutely summing. In the language
of that paper this is the Grothendieck property of $U^*$. His corresponding
result for the disc algebra \cite[Corollary~2.7]{BA} treats both sides of
the duality.

The manuscript \cite{PI}, curated by Ivanisvili, gives a negative answer
for $U^*$ by constructing uniformly complemented copies of $\ell_1^m$
in $U$. Its Remark~12 asks the question about $U$ above. Those same
copies do not supply an obstruction, since maps from $\ell_1^m$ to Hilbert
space have $2$-summing norm bounded by an absolute multiple of their norm.
We recall a direct verification in Section~\ref{sec:Hilbert}.
Lef\`evre and Rodr\'iguez-Piazza \cite{LR} proved in this setting that
absolutely summing operators into $K$-convex spaces are compact.
Here we ask how far a compact operator with Hilbert space range can be
from belonging to a summing ideal.

For a finite set $S$ of characters of a compact abelian group $G$, let
$E_S$ be its complex linear span in $C(G)$ with the supremum norm.
Coordinate characters on $\T^m$ give $\ell_1^m$. Products of one character
from each of two disjoint groups of $m$ coordinates give the space of
bilinear forms on $\ell_\infty^m\times\ell_\infty^m$.
Inside the latter space a Fourier matrix determines a contractively
complemented subspace uniformly isomorphic to $\ell_2^m$.
We prove a single embedding theorem valid for both spectra and for arbitrary
relations among the characters.

\subsection{Main results}

All spaces and operators are complex. A complemented embedding of $E$ in $X$
with constant $C$ consists of bounded linear maps $J:E\to X$ and $Q:X\to E$
with $QJ=I_E$ and $\|J\|\,\|Q\|\le C$.

\begin{theorem}\label{th:main}
There is an absolute constant $C$ such that $E_S$ embeds complementably in
$U$ with constant $C$ for every compact abelian group $G$ and every finite
$S\subset\widehat G$. The range of the embedding consists of analytic polynomials.
The same conclusion holds for the space
$$
 U_{\rm sym}=\{g\in C(\T)\mid
 S_n^{\rm sym}g\to g\text{ uniformly}\},\quad
 \|g\|_{U_{\rm sym}}=\sup_n\|S_n^{\rm sym}g\|_\infty,
$$
where $S_n^{\rm sym}g=\sum_{|k|\le n}\widehat g(k)e(k\,\cdot)$.
\end{theorem}

The embedding need not preserve the ordering of the original characters.
Even for an interval of integers, preserving that order would cause a difficulty. A cutoff of a
trigonometric polynomial can cost a logarithmic factor in the uniform norm.
We introduce a further polynomial whose individual coefficients are small and
whose partial sums are uniformly bounded. A Taylor cutoff leaves at most one
incomplete copy of the original frequency pattern, and that copy carries
one small coefficient. In the reverse map a positive kernel controls the
entire frequency interval. To delete a frequency $j$ we use a quadratic
phase with parameter proportional to $s-j$ at frequency $s$.
At $s=j$ one factor disappears. This saves a power in the absolute sum of
the Fourier coefficients. The quadratic phases and the normalized Dirichlet
kernel used to exploit this saving come from \cite{PI}. We include the
estimates needed here so that the proofs are independent of its conclusions.

For $1\le p<\infty$ and a bounded linear map $T:X\to Y$, let $\pi_p(T)$
be the least $K$ such that
\begin{equation}\label{eq:pi}
\left(\sum_j\|Tx_j\|^p\right)^{1/p}
\le K\sup_{x^*\in B_{X^*}}\left(\sum_j|x^*(x_j)|^p\right)^{1/p}
\end{equation}
for every finite sequence in $X$, with value infinity if no such $K$ exists.
Here $B_{X^*}$ denotes the closed unit ball. We call $T$ $p$-summing when
$\pi_p(T)$ is finite.

\begin{theorem}\label{th:operators}
Let $X=U$ or $U_{\rm sym}$. The spaces $\ell_2^m$ embed complementably in
$X$ with an absolute constant. Uniformly for $m\ge1$ and $1\le p<\infty$,
$$
\sup_{0\ne T:X\to\ell_2^m}\frac{\pi_p(T)}{\|T\|}
\sim 1+\sqrt{m/p}.
$$
There exists a single compact operator $T:X\to\ell_2$ for which
$\pi_p(T)=\infty$ for every finite $p\ge1$.
\end{theorem}

For Banach spaces $X_j$ write $(\bigoplus_j X_j)_{c_0}$ for the space of
sequences $x_j\in X_j$ with $\|x_j\|\to0$, equipped with the supremum norm.
When $X_j=X$ for all $j$ we write $c_0(X)$.

\begin{theorem}\label{th:copies}
The space $U$ is isomorphic to $c_0(U)$. For any sequence of finite character
sets $S_j$, possibly on different compact abelian groups,
$(\bigoplus_j E_{S_j})_{c_0}$ embeds complementably in $U$ with an absolute
constant. The same holds for $(\bigoplus_j\ell_2^{m_j})_{c_0}$.
\end{theorem}

\subsection{Organization}
Section~\ref{sec:pre} reduces the problem to integer spectra and gives the
one-variable estimates. Section~\ref{sec:embed} proves Theorem~\ref{th:main}.
Section~\ref{sec:Hilbert} constructs the Euclidean subspaces and estimates
summing norms. Section~\ref{sec:c0} localizes infinitely many copies of $U$
on disjoint arcs.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item All compact groups carry Haar probability measure.
For an integer spectrum we identify $s$ with $t\mapsto e(st)$.
\item The Wiener norm $\|f\|_{\A}$ is the sum of the moduli of the Fourier
coefficients of $f$. For a polynomial on $\T$ we write $P_{\le n}$ for
projection onto all frequencies at most $n$, including negative frequencies.
\item We write $A_1\lesssim A_2$ for $A_1\le C A_2$ with an absolute constant.
A subscript indicates allowed dependence. We write $A_1\sim A_2$ when both
inequalities hold.
\end{itemize}

\section{Reduction to the circle and estimates for quadratic phases}\label{sec:pre}
\subsection{The norm of a finite character sum}

For $n\ge1$ let
$$
K_n(t)=\frac1n\left|\sum_{j=0}^{n-1}e(jt)\right|^2
=\sum_{|j|<n}(1-|j|/n)e(jt).
$$
We will use its positivity twice. First it extends a function on a finite
cyclic group without increasing the norm. Later it bounds a recovery map
on a full interval of frequencies before the unwanted ones are removed.

\begin{lemma}\label{le:group}
Each $E_S$ embeds complementably with constant at most two in $E_{S'}$
for some finite $S'\subset\Z$.
\end{lemma}
\begin{proof}
The map $x\mapsto (\gamma(x))_{\gamma\in S}$ sends $G$ onto a closed
subgroup of a finite torus, preserving the supremum of each character sum.
This subgroup has the form $\T^k\times\prod_i\Z/n_i\Z$ up to a topological
group isomorphism. Indeed, the subgroup is the common kernel of its integer
character relations. To see this, a translate by any point annihilating
all the relations has the same Haar probability measure as the subgroup,
since their Fourier coefficients agree. Trigonometric polynomials are dense
in the continuous functions, so the two supports agree. The asserted form
now follows by applying integer row and column operations to obtain the
Smith normal form of the lattice of relations.

For a cyclic variable use the extension
$$
R_nf(t)=\frac1n\sum_{j=0}^{n-1}f(j)K_n(t-j/n).
$$
The weights are nonnegative and sum to one by the Fourier expansion.
At $t=j/n$ the extension equals $f(j)$. The character $j\mapsto e(aj/n)$
extends to a polynomial supported on the integers $l$ with $|l|<n$ and
$l\equiv a\bmod n$. Replace each cyclic component of each character by all
these possible frequencies and retain the original torus components.
Applying the extensions successively gives a contraction into the resulting
torus spectrum. Restriction to the grids is a contraction back onto $E_S$,
since each new character restricts to an original character.

Now take a finite spectrum $F\subset\Z^d$. For a large integer
$L$ restrict to $t\mapsto(t,Lt,\ldots,L^{d-1}t)$. Its image is
$1/(2(L-1))$-dense in the maximum metric. After fixing the first coordinate,
adjust $t$ at step $j$ by at most $1/(2L^{j-1})$ to obtain the prescribed
$j$th coordinate. The subsequent changes in each coordinate have the
stated geometric sum. A polynomial $f$ in the unit ball of $E_F$ has
coefficients of modulus at most one, hence Lipschitz constant at most
$2\pi\sum_{\nu\in F}\|\nu\|_1$. For $L$ sufficiently large restriction
therefore preserves at least half the norm. It maps onto the full span of
the resulting integer characters. Its inverse on that span completes the
proof. The zero space and the constant functions require no reduction.
\end{proof}

\subsection{Partial sums of quadratic exponentials}

We use the periodic phase from \cite{PI}. Define
$$
\sigma(t)=
\begin{cases}
t^2/2 & -1/4\le t\le1/4,\\
1/16-(t-1/2)^2/2 & 1/4\le t\le3/4
\end{cases}
$$
and extend it with period one. The derivative is continuous and Lipschitz
with constant one. Set $h_a=e(a\sigma)$ for $a\in\R$.

\begin{lemma}\label{le:phase}
For $|a|\ge1$ and any interval $I$ of integers,
$$
\|\widehat h_a\|_\infty\lesssim |a|^{-1/2},\quad
\|h_a\|_{\A}\lesssim |a|^{1/2},\quad
\left\|\sum_{k\in I}\widehat h_a(k)e(k\,\cdot)\right\|_\infty\lesssim1 .
$$
The last bound also holds for $a=0$.
\end{lemma}
\begin{proof}
Write $A_0=|a|$. On either quadratic piece any integral of a linear
modulation of $h_a$ over a subinterval has modulus $O(A_0^{-1/2})$.
Indeed, the region where the phase derivative has modulus at most
$\sqrt{A_0}$ has length at most $2/\sqrt{A_0}$. On either remaining interval
integrate by parts, using monotonicity of the reciprocal derivative.
This proves the first estimate. For $|k|\le A_0$ use Cauchy--Schwarz and
$\|h_a\|_2=1$. The sum over the remaining frequencies is bounded by
$$
\left(\sum_{|k|> A_0} k^{-2}\right)^{1/2}
\frac{\|h_a'\|_2}{2\pi}\lesssim\sqrt{A_0}.
$$

To prove the last bound it suffices to control each projection onto a
half-line. After modulation this follows from the bound for the periodic
Hilbert transform of $h_a(t)e(-nt)$, uniformly in $n\in\Z$.
For clarity, the periodic principal value with kernel $\cot(\pi u)$
has multiplier $-i\sgn k$. To see this, integrate
$e(-ku)\cot(\pi u)$ on a symmetric punctured interval about zero.
The even part of the exponential makes no contribution. For $k>0$ the
integral of $\sin(2\pi k u)\cot(\pi u)$ over a period is one, by the identity
$$
 \sin(2\pi k u)\cot(\pi u)
 =1+\cos(2\pi k u)+2\sum_{l=1}^{k-1}\cos(2\pi l u).
$$
The opposite sign follows by oddness in $k$. Subtracting the central
value in the principal value integral leaves a bounded integrand for
a continuously differentiable input, so Fubini gives the multiplier identity.
The output is continuous by dominated convergence. Thus a half-line
projection is a linear combination of this transform, the identity and
the constant projection, with bounded coefficients. The kernel differs from $1/(\pi u)$ on $[-1/2,1/2]$ by a bounded
function. Let $r=\min(1/2,A_0^{-1/2})$. For $|u|\le r$ replace
$a\sigma(t-u)-n(t-u)$ by its affine approximation at $u=0$.
The integrated error is bounded by $C A_0\int_0^r u\,du\lesssim1$.
The principal value for the affine phase is bounded by the uniform
boundedness of $\int_0^v\sin u\,du/u$, which follows by integration by parts
on $[1,v]$ for $v>1$ and by symmetry for $v<0$.
On $2^jr<|u|\le\min(2^{j+1}r,1/2)$ split at the finitely many changes of
curvature. The subinterval estimate above and integration by parts against
$1/u$ give a bound $C A_0^{-1/2}/(2^jr)$. When these intervals occur,
$r=A_0^{-1/2}$, so the bounds sum to a constant.
\end{proof}

\begin{corollary}\label{co:flat}
For every $m\ge1$ there is a trigonometric polynomial $P$ such that
$$
\|P\|_\infty\le1,\quad \|P\|_2^2\ge1/2,\quad
\|\widehat P\|_\infty\le1/m,\quad \sup_n\|P_{\le n}P\|_\infty\lesssim1 .
$$
\end{corollary}
\begin{proof}
Choose $a$ large enough for the coefficient bound in Lemma~\ref{le:phase}.
Cut the Fourier series of $h_a$ to an interval with Wiener error at most
$1/10$ and divide by $11/10$. The resulting $L^2$ norm is at least $9/11$.
Each partial sum is an interval projection of $h_a$ times $10/11$.
\end{proof}

\section{A complemented embedding for every finite spectrum}\label{sec:embed}
\subsection{Separating retained and discarded frequencies}

By Lemma~\ref{le:group} assume $\emptyset\ne S\subset\Z$. Set $m=|S|$,
take $P$ as in Corollary~\ref{co:flat}, and choose a positive integer $K$ so that
$$
S\subset I_K=\{s\in\Z\mid |s|<K\},\quad
\max_{s\in S}|s|/K<1/(100m),\quad 2K-1>m.
$$
Let $\D=I_K\setminus S$, $b=|\D|$, and $\rho_s=1-|s|/K$ for $s\in I_K$.
Fix $0<\delta\le\min(1/(1000m),1/(10K))$. The order of choices will be important. Once $P,K,\delta$ are fixed we
choose an integer $R$ as large as required by the recovery estimate below.
The cutoffs and all the frequency separations are chosen afterwards. Let $C_0\ge1$ dominate the constants in
Lemma~\ref{le:phase} and write $\eta=C_0/\sqrt R\le1/2$.
For $s\in I_K$ consider the function on $\T^b$ given by
\begin{equation}\label{eq:tensor}
H_s((t_j)_{j\in\D})=\prod_{j\in\D} h_{R(s-j)}(t_j).
\end{equation}
If $s\in S$, every coefficient has modulus at most $\eta^b$.
If $s\in\D$, the factor indexed by $s$ equals one and the remaining
parameters have modulus at most $2KR$. Consequently
\begin{equation}\label{eq:save}
\|H_s\|_{\A}\le C_K R^{(b-1)/2}\quad (s\in\D)
\end{equation}
with $C_K$ independent of $R$. We use these two estimates on opposite
sides of the embedding.

Replace each factor in \eqref{eq:tensor} by an interval truncation of its
Fourier series divided by the larger of one and the uniform norm of the
truncation. Keep the constant factors unchanged. The replacements
converge in the Wiener norm. By submultiplicativity and finiteness we can
make every product error at most $\delta$. The new factors have uniform
norm at most one. The coefficient bound for $s\in S$ and \eqref{eq:save}
still hold since we only drop coefficients and scale down.

Order $\D$ and let $T_0$ bound the absolute frequencies of all truncated
factors. Assign to coordinate number $l$ the weight $w_j=B^{b-l}$ for
an integer $B>4T_0+2$. Then $\nu\mapsto\sum_j w_j\nu_j$ is injective on
the box $[-T_0,T_0]^b\cap\Z^b$ and respects lexicographic order. Indeed, at
the first differing coordinate the remaining coordinates contribute at
most $2T_0/(B-1)$ times its weight to the difference.
Substitute $t_j=w_j u$ and multiply by $e(Dsu)$, with $D$ an integer
larger than $4T_0\sum_j w_j$. The resulting polynomials $G_s$ occupy
disjoint frequency intervals. Their untruncated counterparts are
\begin{equation}\label{eq:affine}
\begin{aligned}
g_s(u)&=\alpha(u)e(s\beta(u)),\\
\alpha(u)&=e\left(-R\sum_{j\in\D}j\sigma(w_j u)\right),\quad
\beta(u)=Du+R\sum_{j\in\D}\sigma(w_j u).
\end{aligned}
\end{equation}
Pullback cannot increase the Wiener norm, even if frequencies outside
the box coincide. Thus $\|G_s-g_s\|_{\A}\le\delta$ and $1-\delta\le|G_s|\le1$.

For $s\in S$ we have
\begin{equation}\label{eq:prefix}
\|\widehat G_s\|_\infty\le\eta^b,\quad \sup_n\|P_{\le n}G_s\|_\infty\lesssim1.
\end{equation}
For the second estimate partition a lexicographic initial segment by the first
coordinate where an index falls strictly below the last index of the segment.
For coordinate $l$ the preceding factors contribute single coefficients,
the $l$th contributes an interval sum and the remaining factors occur in full.
The norm is bounded by $C_0\sum_{l=1}^b\eta^{l-1}+\eta^b$, including the
last index. For $s\in\D$ we retain $\|G_s\|_{\A}\le C_K R^{(b-1)/2}$.

Increase $D$ so that
\begin{equation}\label{eq:average}
\sup_v\int_\T K_K(v-\beta(u))\,du\le 3/2.
\end{equation}
For every nonzero $s\in I_K$ the integral of $e(-s\beta)$ is a Fourier
coefficient of a fixed continuous function at $sD$ and tends to zero
as $D$ increases. Only finitely many such coefficients occur.

\subsection{Controlling the incomplete part of a Taylor sum}

Choose an integer $W$ greater than four times the largest absolute frequency
of all $G_s$ and set $B_s(u)=P(Wu)G_s(u)$ for $s\in I_K$. The frequency
sets for distinct $s$ are disjoint. Within each $B_s$ the translates by
distinct frequencies of $P(W\,\cdot)$ are disjoint as well. Hence
\begin{equation}\label{eq:mass}
\|B_s\|_2^2=\|P\|_2^2\|G_s\|_2^2,\quad
\|\widehat B_s\|_\infty\le\eta^b/m\quad(s\in S).
\end{equation}
For $f(v)=\sum_{s\in S}a_s e(sv)$ let $F=\sum_{s\in S}a_s G_s$ and
$B_f=\sum_{s\in S}a_s B_s$. Since $|a_s|\le\|f\|_\infty$,
\eqref{eq:affine} gives
$$
\|F\|_\infty\le\|\alpha(f\circ\beta)\|_\infty+\delta\sum_{s\in S}|a_s|
\le(1+m\delta)\|f\|_\infty .
$$
A frequency cutoff in $B_f=P(W\,\cdot)F$ includes some complete translates
of $F$ and at most one incomplete translate. The complete ones together
are a partial sum of $P$ at $Wu$ times $F(u)$. At a partially retained
frequency $l$ of $P$ the contribution has norm bounded by
$$
|\widehat P(l)|\sum_{s\in S}|a_s|\sup_n\|P_{\le n}G_s\|_\infty
\lesssim m^{-1}\sum_{s\in S}|a_s|\le\|f\|_\infty .
$$
Consequently
\begin{equation}\label{eq:bf}
\sup_n\|P_{\le n}B_f\|_\infty\lesssim\|f\|_\infty,\quad
\|\widehat B_f\|_\infty\le\eta^b\|f\|_\infty/m .
\end{equation}

Let $D_L(t)=\sum_{|k|\le L}e(kt)$ and choose $L$ so that
$\eta^{-b}\le X=\|D_L\|_1\le 2\eta^{-b}$. This is possible since
$\|D_L\|_1\sim\log(2+L)$ and successive values differ by at most two.
The comparison follows by integrating
$|\sin((2L+1)\pi t)/\sin(\pi t)|$ on $(0,1/2)$, using the middle half of
each full oscillation of the absolute sine for the lower bound and the
bound $2L+1$ near zero. Following \cite{PI}, let
$$
H=D_L/X,\quad \chi=\tfrac13(2K_{2L}-K_L)*\sgn D_L .
$$
The multiplier $2\widehat K_{2L}-\widehat K_L$ equals one on $[-L,L]$.
Thus $\|\chi\|_\infty\le1$, $\int H\chi=1/3$ and
$\supp\widehat\chi\subset[-2L,2L]$. Every initial sum of $\chi$ has norm
$O(X)$ by convolution with an interval kernel of length at most $4L+1$,
whose $L^1$ norm is $O(\log(2+L))$ by the same sine estimate.

For an integer $M>4L$ to be fixed shortly take a positive integer $q$ large enough that
$q+Mk>2L$ for every frequency $k$ of every $B_s$. Define
\begin{equation}\label{eq:embed}
Jf(t)=e(qt)\chi(t) B_f(Mt).
\end{equation}
Each frequency $k$ gives a translated copy of $\chi$ and these copies
are disjoint in frequency. In a Taylor sum the complete copies together
are controlled by the first bound of \eqref{eq:bf}. The only incomplete
copy costs at most $C X\|\widehat B_f\|_\infty\lesssim\|f\|_\infty$ by the
second bound there. This proves $\|Jf\|_U\lesssim\|f\|_\infty$.

\subsection{Recovering the prescribed spectrum}

For $h\in U$ set
$$
\Lambda_s h=\int_\T h(t)e(-qt)H(t)\overline{B_s(Mt)}\,dt ,
\quad Q_1 h(v)=\sum_{s\in S}\rho_s e(sv)\Lambda_s h .
$$
First sum over all of $I_K$. By \eqref{eq:affine} and $\|P\|_\infty\le1$,
$$
\left|\sum_{s\in I_K}\rho_s e(sv)\overline{B_s(u)}\right|
\le K_K(v-\beta(u))+2K\delta .
$$
At $u=Mt$ the integral of this bound against $|H(t)|\,dt$ is at most
three for all sufficiently large $M$, uniformly in $v$. Indeed,
$\int |H|=1$ and for each fixed continuous $\phi$,
$\int |H(t)|\phi(Mt)\,dt\to\int\phi$ by polynomial approximation and
the Riemann--Lebesgue lemma. Apply this to the finitely many functions
$e(-s\beta)$ and use \eqref{eq:average}. The full sum therefore contributes
at most $3\|h\|_\infty$.

For the discarded frequencies the gain comes from
\begin{equation}\label{eq:dir}
\left|\int_\T h(t)e(-nt)H(t)\,dt\right|
=\frac{|S_{n+L}h(0)-S_{n-L-1}h(0)|}{X}
\le\frac{2\|h\|_U}{X}.
\end{equation}
Expand $B_s$ for $s\in\D$ in its Fourier series. By \eqref{eq:save}
the cost of discarding these terms is bounded by
$$
\frac{4K C_K\|P\|_{\A}R^{(b-1)/2}}{X}\|h\|_U
\le 4K C_K\|P\|_{\A} C_0^b R^{-1/2}\|h\|_U .
$$
Choose $R$ large enough that this last coefficient is at most one.
Only $K,b,P$ and absolute constants enter the choice, so it precedes
all truncations and choices of frequency separations. Hence $\|Q_1\|\le4$.

Since $\chi H$ has degree at most $3L<M$, integrating against
$B_f(Mt)\overline{B_s(Mt)}$ retains just its mean times $\int\chi H$.
By disjointness and \eqref{eq:mass},
$$
Q_1J f=\sum_{s\in S} d_s a_s e(s\,\cdot),\quad
d_s=c\rho_s\|G_s\|_2^2,\quad c=\|P\|_2^2/3\ge1/6 .
$$
We have $|1-d_s/c|\le 1/(100m)+2\delta<1/(50m)$.
The multiplier with entries $1-d_s/c$ has norm at most $1/50$ on $E_S$,
by summing the moduli and using $|a_s|\le\|f\|_\infty$.
Hence $(Q_1J)^{-1}$ is uniformly bounded and $Q=(Q_1J)^{-1}Q_1$ is a left inverse.

\subsection{Symmetric partial sums}

For $h\in U_{\rm sym}$ write $S_n^{\rm sym}h=\sum_{|k|\le n}\widehat h(k)e(k\,\cdot)$.
Use the same embedding and replace $h(t)$ in $\Lambda_s$ by $h(t)+h(-t)$,
as in \cite[Corollary~9]{PI}. The full sum now costs at most
$6\|h\|_\infty$. Every $n=q+Mk$ used in \eqref{eq:dir} exceeds $2L$,
so the numerator for the modified functional is precisely
$|S_{n+L}^{\rm sym}h(0)-S_{n-L-1}^{\rm sym}h(0)|$.
The reflected part of $Jf$ contributes zero to the recovery integrals,
since $Jf(-t)$ and the other factor have only negative frequencies.
This proves Theorem~\ref{th:main}.

\section{Operators into Hilbert space}\label{sec:Hilbert}
\subsection{The choice of a Euclidean subspace}

We first explain why an $\ell_1$ block alone would not suffice. Normalize
$T:\ell_1^m\to\ell_2$ to have norm one and let $u_j=Te_j$. In the span of
these vectors take a standard complex Gaussian vector $g$ with covariance
the identity. We use the inner product linear in its first argument.
Write $Z_j=\langle u_j,g\rangle$ and take
$\xi_j=\|u_j\|Z_j/|Z_j|$, with value zero if $Z_j=0$.
For any vector $v$ in the span, the orthogonal Gaussian decomposition
along $u_j$ gives
$$
 \E\,\xi_j\overline{\langle v,g\rangle}
 =c\langle u_j,v\rangle,\quad c=\E|g_1|=\sqrt{\pi}/2 .
$$
Indeed the perpendicular component has zero conditional mean and
$\E|Z_j|=c\|u_j\|$. Multiply by the coefficients of $x\in\ell_1^m$,
sum in $j$ and take $v=Tx$. Cauchy--Schwarz yields
$c^2\|Tx\|^2\le\E|\sum_j x_j\xi_j|^2$. Since $|\xi_j|\le1$, summation
over any finite family of inputs proves $\pi_2(T)\le1/c$.
We now replace the independent coordinate characters by products of
two such characters.

\subsection{A contractive projection on bilinear forms}

Let $E$ be the space of $m$ by $m$ matrices with norm
$$
\|B\|_E=\sup_{|z_i|=|w_j|=1}\left|\sum_{i,j}B_{ij}z_iw_j\right|
       =\sup_{|w_j|=1}\|Bw\|_1 .
$$
This is a character space on $\T^{2m}$. Index the rows and columns by
$\Z/m\Z$ and let $H_{ij}=e(ij/m)$. Define
$$
J_0x=m^{-1}H\diag(x),\quad (Q_0B)_j=\sum_i\overline{H_{ij}}B_{ij}.
$$
We have $Q_0J_0=I$ and $\|J_0\|\le1$, since
$$
\|J_0x\,w\|_1\le\sqrt m\|J_0x\,w\|_2=\|\diag(x)w\|_2=\|x\|_2
$$
when $|w_j|=1$. For independent uniform circle variables $w_j$ the sum
$Z=\sum b_j w_j$ satisfies $\E|Z|^2=\|b\|_2^2$ and
$\E|Z|^4=2\|b\|_2^4-\sum|b_j|^4$ by expansion. Thus
$\E|Z|^2\le(\E|Z|)^{2/3}(\E|Z|^4)^{1/3}$ gives
$\sqrt2\,\E|Z|\ge\|b\|_2$. Applying this row by row yields
$$
\|Q_0B\|_2\le\sum_i\left(\sum_j |B_{ij}|^2\right)^{1/2}
\le\sqrt2\,\E\|Bw\|_1\le\sqrt2\|B\|_E .
$$
In fact, $J_0Q_0$ is contractive, since
$(J_0Q_0B)_{ij}=m^{-1}\sum_{s\bmod m}\overline{H_{sj}}B_{i+s,j}$
is an average of isometries. Theorem~\ref{th:main} now gives, for
$X=U$ and $X=U_{\rm sym}$, operators
\begin{equation}\label{eq:block}
J_m:\ell_2^m\to X,\quad Q_m:X\to\ell_2^m,\quad
Q_mJ_m=I,\quad \|J_m\|\le1,\quad\|Q_m\|\lesssim1
\end{equation}
after rescaling.

\subsection{Dependence on rank and exponent}

Let $\sigma_m$ be uniform probability on the complex Euclidean unit sphere.
For $I_m$ the identity of $\ell_2^m$ we have
\begin{equation}\label{eq:sphere}
\pi_p(I_m)=\left(\int |u_1|^p\,d\sigma_m(u)\right)^{-1/p}.
\end{equation}
Indeed, averaging the $p$th powers on the right of \eqref{eq:pi} over
unit functionals proves the upper bound by unitary invariance.
For the reverse bound partition the sphere into finitely many Borel sets
of diameter at most $\epsilon$, choose one point per nonempty set and
multiply it by the $1/p$ power of the measure of that set. The sum of
the $p$th powers of the norms is one. The corresponding sums for unit
functionals converge uniformly to the integral in \eqref{eq:sphere}
as $\epsilon\to0$, by uniform continuity on the product of two spheres.
This proves the equality.

For $m\ge2$ and $0<t<1$,
$\sigma_m\{|u_1|>t\}=(1-t^2)^{m-1}$. Indeed, normalizing a vector of
independent standard complex Gaussians gives $\sigma_m$. Their squared
moduli are independent exponentials of mean one, so conditioning on the
last $m-1$ and taking the Laplace transform gives the formula.
At $t=\sqrt{\min(p,m)/(2m)}$ the probability is at least $e^{-p}$
by $\log(1-v)\ge-2v$ for $0\le v\le1/2$.
For the other direction, integration of the bound $e^{-(m-1)t^2}$ gives
$$
\int |u_1|^p\,d\sigma_m(u)\le
\min\{1,(m-1)^{-p/2}\Gamma(1+p/2)\}.
$$
Stirling's estimate and the trivial case $m=1$ thus give
$\pi_p(I_m)\sim1+\sqrt{m/p}$ for all the stated parameters.

By \eqref{eq:pi}, $\pi_p(ATB)\le\|A\|\pi_p(T)\|B\|$ for bounded
compositions. Thus every $T:X\to\ell_2^m$ satisfies
$\pi_p(T)\le\pi_p(I_m)\|T\|$, while \eqref{eq:block} gives
$\pi_p(Q_m)\ge\pi_p(I_m)$. Finally choose $m_j=2^{4j}$ and define
$$
Tx=(2^{-j}Q_{m_j}x)_{j\ge1}\in
\left(\bigoplus_{j\ge1}\ell_2^{m_j}\right)_2 .
$$
This is a norm limit of finite rank operators since the norms of the $Q_m$
are uniformly bounded. Projecting onto the $j$th component gives
$\pi_p(T)\ge2^{-j}\pi_p(I_{m_j})\to\infty$ for each fixed $p$.
This proves Theorem~\ref{th:operators}.

The same conclusion about a compact operator holds on $X^*$.
Indeed, $J_m^*Q_m^*=I$ on the Euclidean dual, so we can use $J_{m_j}^*$
in place of $Q_{m_j}$ in the construction, identifying the dual with a
Euclidean coefficient space. The bound on $\|Q_m^*\|$ is uniform.
For $X=U$ this recovers the negative answer in \cite{PI} and gives a
single compact example for the whole range of exponents.

\subsection{Finite sums with different norms}

The finite spectrum theorem also contains the following family of examples.
Start with finite-dimensional Euclidean spaces and use any finite sequence
of finite $\ell_1$ and $\ell_\infty$ sums, in any order. Every space obtained
this way embeds complementably in $U$ and $U_{\rm sym}$ with a common
constant independent of the number of operations.

To verify this, represent each initial Euclidean space by the maps
$J_0,Q_0$ above with norms at most one and $\sqrt2$, respectively.
At each subsequent step retain a character space on the outside and the
same two bounds for the maps. Suppose the current outer spaces are
$E_{S_i}$ on groups $G_i$, $1\le i\le n$. Their $\ell_1$ sum is itself
a character space on $\T^n\times\prod_i G_i$, via
$$
(f_i)_i\mapsto\sum_i e(t_i)f_i(g_i).
$$
The independent phases give equality of norms by aligning the maximizing
values. Call this space $E$. The space $\ell_\infty^n(E)$ is also a
character space, by adjoining a cyclic group of order $n$ and allowing
all frequencies in that variable. Its diagonal subspace, which takes
only the $i$th summand of $E$ at point $i$ of the cyclic group, is
the desired $\ell_\infty$ sum of the $E_{S_i}$. Deleting the other
coordinates is a contraction. The direct sums of the inner maps have
norms bounded by the largest of the corresponding norms. This proves the
induction without any accumulation of constants. Apply
Theorem~\ref{th:main} once at the end.

\section{Countably many copies of the analytic space}\label{sec:c0}
\subsection{Localization and recovery}

Choose disjoint nondegenerate closed arcs $I_i$ of the unit circle,
$i\ge1$, and interior points $\zeta_i\in I_i$. Write $z=e(t)$.
For integers $m_i$ to be chosen let
$$
a_i(z)=\left(\frac1{m_i}\sum_{k=0}^{m_i-1}(\overline{\zeta_i}z)^k\right)^2,
\quad c_i=\int_\T |a_i|^2 .
$$
Then $\|a_i\|_{\A}=1$, $\int |a_i|=1/m_i$ and $c_i\ge1/(2m_i-1)$
by Cauchy--Schwarz on the coefficients. Their moduli form a triangular
sequence of maximum $1/m_i$. Summation by parts for any initial segment
therefore gives
$$
|S_n a_i(z)|\lesssim\min\{1,(m_i|z-\zeta_i|)^{-1}\}.
$$
Also $|a_i(z)|\le4/(m_i|z-\zeta_i|)^2$ by the geometric sum formula.
Fix $\delta=1/20$. Choose $m_i$ large enough that off $I_i$
\begin{equation}\label{eq:off}
\sup_n|S_n a_i|\le\delta 2^{-i},\quad m_i|a_i|\le\delta .
\end{equation}

Choose even integers $D_i\to\infty$ with $b_i=D_i/2$ and
$b_i+\deg a_i<D_i$. Initially for finite sequences of analytic polynomials set
$$
J_i f(z)=z^{b_i}a_i(z)f(z^{D_i}),\quad
J(f_i)=\sum_i J_i f_i .
$$
In a fixed Taylor sum the $i$th summand is $z^{b_i}a_i(z)$ times a
partial sum of $f_i$ at $z^{D_i}$, plus at most one term consisting of
a coefficient of $f_i$ times a modulated partial sum of $a_i$.
Several indices $i$ can contribute incomplete terms. By \eqref{eq:off}
and disjointness of the arcs their total modulus is bounded by
$(1+\delta)\sup_i\|f_i\|_U$. The complete terms have the same bound.
Analytic polynomials are dense in $U$, since the norm of the tail of a
uniformly convergent series is controlled by its uniform Cauchy bound.
It follows that $J:c_0(U)\to U$ is bounded by $2(1+\delta)$.

For an analytic polynomial $g$ define
$$
Q_i g(w)=\frac{1}{c_iD_i}
       \sum_{z^{D_i}=w} z^{-b_i}\overline{a_i(z)}g(z).
$$
The root average keeps exactly the terms with frequency a multiple of $D_i$.
There are no negative multiples, since $b_i+\deg a_i<D_i$.
A surviving term of output degree $k$ uses input frequencies in
$[kD_i,(k+1)D_i-1]$. Hence
\begin{equation}\label{eq:roots}
S_lQ_i g=Q_i S_{(l+1)D_i-1}g,\quad Q_iJ_i=I.
\end{equation}
The second identity uses the root average of $|a_i|^2$, which equals $c_i$
by its degree. The root average of $|a_i|$ equals $1/m_i$ since it too
is a trigonometric polynomial of degree less than $D_i$. Thus $\|Q_i\|\le2$
on $U$. For each fixed polynomial $g$, $Q_i g=0$ eventually because
$b_i\to\infty$. By density $Q=(Q_i)_i$ maps $U$ boundedly into $c_0(U)$.

\subsection{The off-diagonal terms}

Let $(f_j)\in c_0(U)$ with $\sup_j\|f_j\|_U\le1$ and fix $i$. Every Taylor sum of
$g=\sum_{j\ne i}J_j f_j$ is bounded by $2\delta$ on $I_i$, by applying
\eqref{eq:off} to all $j\ne i$. Everywhere it is bounded by $2(1+\delta)$.
Use \eqref{eq:roots} and split the root average over $I_i$ and its
complement. The first part costs at most $4\delta$, since the average
of $|a_i|$ over all roots is $1/m_i$. On the complement use
$|a_i|\le\delta/m_i$ to obtain $4(1+\delta)\delta$. Therefore
$$
\|QJ-I\|\le4\delta+4(1+\delta)\delta<1.
$$
Writing $R=(QJ)^{-1}Q$, we have $RJ=I$. In particular $JR$ is a bounded
projection on $U$ with range $J(c_0(U))$ and kernel $\ker R$.

Let $V=c_0(U)$. We have $U\simeq V\oplus Z$ for some closed complement $Z$,
where $\simeq$ denotes a Banach space isomorphism. Taking $c_0$ sums and
reindexing double sequences gives $V\simeq V\oplus c_0(Z)$.
Since $c_0(Z)\oplus Z\simeq c_0(Z)$, this yields $U\simeq V$.
The remaining assertions of Theorem~\ref{th:copies} follow by applying
the uniformly bounded embeddings and left inverses of
Theorems~\ref{th:main} and \ref{th:operators} coordinatewise in $V$,
rescaling the embeddings to have norm one on each nonzero space.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small
\bibitem{Bo} J. Bourgain, New Banach space properties of certain spaces of analytic
functions, in \textit{Proceedings of the International Congress of Mathematicians}
(Warszawa, 1983), vol.~2, PWN, Warszawa, 1984, 945--951.

\vspace{-0.3cm}
\bibitem{BA} J. Bourgain, New Banach space properties of the disc algebra and
$H^\infty$, Acta Math. {\bf 152} (1984), 1--48.

\vspace{-0.3cm}
\bibitem{PI} P. Ivanisvili (curator), The dual of the space of uniformly convergent
Taylor series does not have the Grothendieck property, manuscript P032,
22 December 2026, \href{https://github.com/paatai/bourgain-problems/blob/7ab159ff2d95380948ce912400edf3264cda8139/papers/p032-uniformly-convergent-taylor-series-dual.pdf}{Bourgain Problems, paper P032}.
\vspace{-0.3cm}
\bibitem{LR} P. Lef\`evre and L. Rodr\'iguez-Piazza, On the structure of spaces of
uniformly convergent Fourier series, Math. Ann. {\bf 338} (2007), 11--31.
\end{thebibliography}
\end{document}